\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper,left=24.5mm,right=24.5mm,top=22mm,bottom=23mm]{geometry}
\usepackage{xcolor,pict2e,flafter,float}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Sharp exponential circuit lower bounds for the noncommutative permanent and determinant},pdfauthor={Yilin Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\bc}{\underline{C}}
\newcommand{\Perm}{\operatorname{Perm}}
\newcommand{\Det}{\operatorname{Det}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\Id}{\mathrm{Id}}

\newcommand{\trank}{\operatorname{R}}
\newcommand{\arank}{\widetilde{\operatorname{R}}}
\title{Sharp exponential circuit lower bounds\\for the noncommutative permanent and determinant}
\author{Yilin Liu}
\date{26 November 2026}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries\@title\par}\vspace{.68em}
{\large\@author\par}\vspace{.30em}{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
The row-ordered permanent and determinant of an $n\times n$ matrix have exact and border circuit size $2^{n+o(n)}$ over every field. We prove a transfer theorem from planar tensor prices to ordered circuits with unrestricted gate reuse. A two-site uncrossing identity gives the full mean-width price of unsigned partition tensors; exterior multiplication gives the signed bound. Rectangular wire networks convert these prices into local encodings while keeping their auxiliary cost constant at every circuit cut. Regular polygon placements yield the exponent one. We also determine the rank exponent of unsigned balanced partition tensors. Universal matching boards and a central-coordinate determinant construction locate the exact noncentral-variable budget threshold: the full exponent is attainable for both row polynomials under a budget $A(n)$ if and only if $A(n)/n\to\infty$.
\end{abstract}

\section{Introduction}
For free generators $x_{ij}$ over a field $K$, put
\[
 w_\pi=x_{1,\pi(1)}\cdots x_{n,\pi(n)},\qquad
 \Perm_n=\sum_{\pi\in S_n}w_\pi,\qquad
 \Det_n=\sum_{\pi\in S_n}\operatorname{sgn}(\pi)w_\pi.
\]
A circuit uses binary sums, differences and ordered products, arbitrary constants, and unrestricted gate reuse. Its size $C_K(f)$ is its number of arithmetic gates. For homogeneous $f$ of degree $d$, the border size $\bc_K(f)$ is the least $s$ for which $f$ lies in the Zariski closure, over $\overline K$, of the degree-$d$ output components of size-$s$ circuits. Intermediate degrees and depth are unrestricted. We omit the subscript when the field is fixed. All logarithms are in base two.

\begin{theorem}\label{thm:main}
For every $\epsilon>0$ there is $N_\epsilon$ such that, over every field and for $n\ge N_\epsilon$,
\[
 \min\{\bc(\Perm_n),\bc(\Det_n)\}\ge2^{(1-\epsilon)n}.
\]
Both polynomials have exact circuit size $O(n2^n)$. Thus each exact and border size is $2^{n+o(n)}$.
\end{theorem}

The upper bound expands one polynomial for every column subset, adding a last-row entry on the right. Cofactor signs give the determinant bound. Our lower bound measures a complete partition tensor at its planar placement. For an $r$-run tile on $b$ columns, the transfer coefficient is its Euclidean price divided by $\pi b$. The normalized prices of balanced tiles are at least the half-perimeter of a regular unit $r$-gon up to a vanishing error. Consequently the coefficients
\[
                \frac{r\sin(\pi/r)}\pi
\]
are all attainable, and tend to one.

Three constructions establish this transfer. First, a two-site uncrossing inequality makes the one-excitation tensor attain its full mean-width price on every planar polygon. A signed version follows by regularizing exterior multiplication. Second, balanced count sectors retain these prices up to a logarithmic loss and admit radial supporting functionals. Third, a rectangle of auxiliary wires keeps each tensor input in a prescribed flat square. Its cost is identical at every point of the square. We apply the resulting local maps after decomposing the circuit into three intervals, so each gate label pays only the width of its three hubs.

The partition calculation also determines a tensor-rank exponent. For fixed $r\ge3$, let $B_{r,a}$ have one coordinate for each $a$-subset of $[ra]$ at each party, with coefficient one exactly on ordered partitions. Writing $\trank$ and $\arank$ for tensor rank and asymptotic rank, Theorem~\ref{thm:balanced-price} gives
\begin{equation}\label{eq:intro-rank}
 \frac{2^{ra}}{\binom{a+r-1}{r-1}^{r}}
 \ \le\ \arank(B_{r,a})\ \le\ \trank(B_{r,a})\ \le\ 2^{ra}.
\end{equation}
For $r=3$, the exponent relative to the local dimension is therefore
$1/h_2(1/3)$, where $h_2$ is binary entropy. Pratt related this tensor family to the Set Cover Conjecture \cite{pratt}. The displayed value determines the balanced tripartitioning exponent studied by Bj\"orklund, Kaski, Koana and Nederlof \cite{bkkn}.

Nisan's rank method gives lower bounds for formulas and branching programs \cite{nisan}. Hrube\v{s}, Wigderson and Yehudayoff connected shared-gate circuits to repeated words and bilinear sums of squares \cite{hwy}. The earlier version of this work treated three-interval cuts and sparse commutation graphs \cite{liu}. Here we use the isometry-invariant Euclidean price system of OpenAI \cite{geo} and its price-extension theorem \cite{mm}. Our uncrossing and rectangle constructions yield the full exponential rate. Sra combined the Euclidean price theorem with the earlier cut of Liu to obtain coefficient $1/2$ over every field, and established multiquadratic composition bounds using Khoruzhii's crossing construction \cite{sra,khor}. Appendix~\ref{sec:sos} gives the bilinear specialization.

Section~\ref{sec:sparse} constructs universal matching boards whose degree is independent of the tensor block size. At maximum noncommutation degree $D$, the exponent is at least $1-O((\log D/D)^{2/3})$, with only $O_D(n)$ nonisolated entries. A central change of coordinates gives an explicit determinant upper bound at fixed noncentral density. Together they characterize the budgets attaining exponent one for both row polynomials: $A(n)/n\to\infty$ is necessary and sufficient, and the maximum degree may tend to infinity arbitrarily slowly (Corollary~\ref{cor:noncentral-threshold}). We retain the degree-three and path constructions, and the matching-algebra simulations.

\section{Tensor prices and interval cuts}\label{sec:geom}
A spectral point is monotone under partywise linear maps, multiplicative on tensor products and additive on direct sums \cite{strassen}. We use a compatible planar price $H$ over $\overline K$ from \cite[Theorems~1.1 and 6.1]{geo}. On a finite set of sites $S$ of positive diameter it is $W(S)$ times the logarithm of a normalized spectral point, where $W(S)$ is half the perimeter of its convex hull, or its length for a segment. In particular, a dimension-$q$ wire costs its endpoint distance times $\log q$, and a common $q$-valued label on $S$ costs $W(S)\log q$.

Prices add on tensor products and decrease under local maps and contractions at a common site. They are nonnegative on nonzero tensors, vanish when all legs coincide, and are jointly convex and positively homogeneous in their placements. Congruent labeled placements have equal prices. Moving a leg of dimension $d$ through distance $\ell$ changes the price by at most $\ell\log d$. For tensors in fixed output spaces on $S$,
\begin{equation}\label{eq:price-sum}
 H\left(\sum_{j=1}^A T_j\right)
 \le\max_j H(T_j)+W(S)\log A.
\end{equation}
The constructions of the summands may use different auxiliary sites. In each fixed format these bounds pass to Zariski closure \cite[Lemma~2.1]{geo}.

\begin{lemma}[Three-interval cut]\label{lem:interval-cut}
Let a homogeneous word polynomial of degree $N\ge3$ have a circuit of size $s$, and let $q_0,\ldots,q_N=q_0$ traverse a circle in order, with consecutive angles less than $\pi$. Its coefficient tensor is a sum of at most $(N+1)^3$ tensors. Each summand has rank at most $H_0=O((N+1)^2(s+1))$ across
\[
                (i,k],\quad(k,j],\quad(i,j]^c,
\]
for a triple whose triangle $q_iq_kq_j$ contains the circle centre.
\end{lemma}
\begin{proof}
Homogenize through degree $N$. Follow an occurrence of a homogeneous gate in positions $(i,j]$, keeping its left and right context. At a sum expand both children with their signs. At a product split at $k$. The hull of the consecutive vertices $q_i,\ldots,q_j$ is the union of the two child hulls and $q_iq_kq_j$. Stop when that triangle contains the centre. Otherwise follow a child hull containing it and absorb the other factor into the context. A leaf spans a point or one short edge, so every descent stops.

For a fixed triple and a fixed stopped product gate, its two child coefficient vectors are fixed. Sum the signed contexts of all its occurrences into one vector on the complementary positions, whose two pieces retain their order. Thus there are at most $H_0$ rank-one terms for that triple, including when a gate has arbitrarily many occurrences. There are at most $(N+1)^3$ triples.
\end{proof}

We record the geometric calculation used with this cut. Suppose
$p_j=\sum_{h\le j}v_h$ agrees, after translation, with the circle vertices $q_j$ of radius $R$. For a stopping triple put $Q_1=q_k,Q_2=q_j,Q_3=q_i$. If $o$ is the centre, choose $\lambda_r\ge0$ with $\sum\lambda_r=2$ and $\sum\lambda_r(Q_r-o)=0$, and set cyclically
\[
 z_r-z_{r+1}=\lambda_r(Q_r-o)/R,\qquad z_1=0.
\]
Then $W(\{z_1,z_2,z_3\})=1$, $\lVert z_r\rVert\le2$, and summation by parts gives
\begin{equation}\label{eq:circle-duality}
       \sum_{h=1}^N\langle v_h,z_{\mathrm{part}(h)}\rangle=2R.
\end{equation}
Degenerate triangles satisfy the same identities. If the prefix vertices have error at most $E$, the right side decreases by at most $2E$.

\begin{corollary}\label{cor:word}
For the repeated word $D_m=\sum_{w\in\{0,1\}^m}z_wz_w$,
\[
 \log(1+\bc(D_m))\ge\frac{2m}{\pi}-O(\sqrt{m\log(m+1)}).
\]
\end{corollary}
\begin{proof}
The $2m$ coefficient positions form $m$ independent binary wires.
Place them successively at $u_j=\exp(\pi\mathrm{i}j/m)$, using complex notation only for the real plane. Paired positions are opposite, so the target price is $2m$. Their prefix sums form a regular polygon of radius $R=1/(2\sin(\pi/(2m)))$. For each cut place its three factors at $tz_1,tz_2,tz_3$. Their common label costs $t\log H_0$. Terminal transport costs at most
$2m-2tR+4mt^2$, by
$\lVert u-tz\rVert\le1-t\langle u,z\rangle+t^2\lVert z\rVert^2/2$.
Equation~\eqref{eq:price-sum} adds $O(\log(m+1))$. Compare with the target, apply closure, and take $t=\sqrt{\log(m+1)/m}$.
\end{proof}

\section{Partition tensors on a plane}\label{sec:partition-geometry}

The tensor $T^\pm_\alpha$, for $\alpha=(a_1,\ldots,a_r)$ with
$\sum a_i=b$, is supported on ordered partitions $(A_1,\ldots,A_r)$
of $[b]$ with $|A_i|=a_i$. Its entries there are $1$ for the plus
sign and the sign of the concatenated increasing lists for the minus
sign. Write $U_b^\pm=\sum_\alpha T^\pm_\alpha$ in the full subset
spaces. Use the homogeneous isometry-invariant Euclidean price $H$
of \cite[Theorem~6.1]{geo}. Write $W(S)$ for the mean width of the
convex hull of the sites $S$, equal in the plane to half its
perimeter, or to its length for a segment.

\begin{lemma}\label{lem:partition-flat}
At $r$ planar sites $S$,
\[
 H(U_b^+;S)=bW(S),\qquad H(U_b^-;S)\ge (b-r)W(S).
\]
\end{lemma}
\begin{proof}
Write $V_S$ for the sum of the binary basis tensors with one excited
site. Then $U_b^+=V_S^{\otimes b}$. Put $h(S)=H(V_S)$. The difference
$\bigotimes_{s\in S}(e_0+t e_1)-\bigotimes_{s\in S}e_0$ has
linear coefficient $V_S$, so a binary diagonal degenerates to $V_S$
and $h(S)\le W(S)$. Adding a site at an existing location is locally
reversible, since the two new local states are $00$ and $10+01$.
Projecting an added site to its vacuum recovers the old tensor.
Convexity in the new position therefore makes $h$ constant throughout
the old hull. We write $h(K)$ for the resulting function of a convex
polygon $K$. Two sites give a wire.

Suppose $I=A\cap B=\{i,j\}$ and $U=A\cup B$. In $V_A\otimes V_B$
denote the excitations by $x,y$. At $s\in I$ send the local basis
$1,x,y,xy$ to $1,tu+\epsilon_s t^{-1}v,t^{-1}v,uv$, respectively,
where $\epsilon_i=1,\ \epsilon_j=-1$. At each unshared site send
the excitation to $tu$ and preserve the vacuum. The degree $-2$
coefficient is $(\epsilon_i+\epsilon_j)v_iv_j=0$. At degree zero,
$u$ occurs once on $U$ and $v$ once on $I$. Given the location
$s$ of $v$, the coefficient of $u_a$ is $1$ for $a\in A$ and
$\epsilon_s$ for $a\in B\setminus A$. Thus the specialization has
two blocks locally equivalent to $V_U$. Their bit is visible at both
$i,j$, since their $v$-flags are complementary. Copying this bit to
the other sites costs at most $W(U)-|i-j|$ by telescoping the
incremental copying bound \cite[Proposition~5.2]{geo}. The resulting
full direct sum costs $h(U)+W(U)$. Hence
\begin{equation}\label{eq:two-site-uncross}
 h(A)+h(B)\ge h(U)+|i-j|.
\end{equation}

Every rectangle has full width price. For the endpoints $S$ of a
segment and a perpendicular vector $v$, put $S_j=S+jv$ and
$R=\operatorname{conv}(S_0\cup S_1)$. Successively append
$S_{j-1}\cup S_j$ to the previous union, with intersection
$S_{j-1}$. By \eqref{eq:two-site-uncross},
$m|v|\le h(\bigcup_{j=0}^m S_j)\le h(S)+m(h(R)-h(S))$.
Division by $m$ gives $h(R)\ge h(S)+|v|=W(R)$.
If a line cuts a full-price polygon $R$ into $P,Q$ along a chord
$[i,j]$, their vertex sets augmented by $i,j$ meet at these two
endpoints. Equation~\eqref{eq:two-site-uncross} gives
$h(P)+h(Q)\ge W(R)+|i-j|=W(P)+W(Q)$. Both pieces have full price.
Cutting an enclosing rectangle by the sides of any polygon proves
the unsigned formula.

For the signed tensor take local spaces $V_s$ with basis $e_{s,1},\ldots,e_{s,b}$. In site order,
$U_b^-$ is the expansion of
$\bigwedge_{j=1}^b(\sum_s e_{s,j})$ in
$\bigwedge(\bigoplus_s V_s)\simeq\bigotimes_s\bigwedge V_s$.
Combining two column families by the exterior product introduces
the sign $(-1)^{\sum_{s>t}p_s q_t}$, for local degree parities
$p_s,q_t$ in the two families. Fixing the vector $p$ makes the sign
local. Each of the ordinary and exterior products is consequently a
sum of at most $2^r$ local images of the other. Their prices differ
by at most $c=rW(S)$. The same parity argument bounds the cost of
reordering sites independently of $b$. Thus $H_b=H(U_b^-;S)$ obeys
$|H_{b+d}-H_b-H_d|\le c$. Fekete's lemma applied to $H_b\pm c$
gives $f(S)=\lim_b H_b/b$, and taking multiples of $b$ yields
$|H_b-bf(S)|\le c$.

For nonempty $I=A\cap B$, put $U=A\cup B$. In one column let
$X=\sum_{s\in A}x_s$, $Y=\sum_{s\in B}y_s$,
$u_D=\sum_{s\in D}u_s$, and $v_I=\sum_{s\in I}v_s$. Send
$x_s$ to $tu_s$ on $A\setminus B$ and $tu_s+t^{-1}v_s$ on $I$. Send $y_s$ to $-tu_s$ on $B\setminus A$ and $t^{-1}v_s$ on $I$.
Taking exterior powers locally sends
\[
 X\wedge Y\ \longmapsto\
 u_U\wedge v_I-t^2u_A\wedge u_{B\setminus A},
\]
since $v_I\wedge v_I=0$ over every field. Apply this map in all $b$
columns and specialize at zero. The comparison of ordinary and
exterior products costs $O_{|U|}(W(U))$, so division by $b$ gives
$f(A)+f(B)\ge f(U)+f(I)$.

The function $f$ is monotone by vacuum projection. Colocated sites
merge reversibly using the exterior power of $e_j\mapsto e'_j+e''_j$,
after reordering them to be adjacent. Joint convexity and homogeneity
pass to the limit. Thus $f$ depends only on the hull as above. For Minkowski addition,
index sites by pairs
of vertices $(x_i,y_j)$ of $K,L$, placing each pair first at $x_i$,
then at $y_j$. Midpoint convexity gives $f(K+L)\le f(K)+f(L)$.
On a segment $U_b^-$ is a dimension-$2^b$ wire up to
local signs. The preceding translate argument now applies to the
vertex set of any polygon $K$ and any $v$, since the overlap contains
the preceding translate of that set. It gives
$f(K+[0,v])\ge f(K)+|v|$, with equality by Minkowski subadditivity.
The difference body $K-K$ is a centrally symmetric polygon and hence
a sum of segments. Therefore
$2f(K)\ge f(K-K)=W(K-K)=2W(K)$ by isometry invariance. The finite
error bound for $H_b$ proves the lemma.
\end{proof}

\begin{theorem}[Balanced partition tensors]\label{thm:balanced-price}
Let $r\ge3$, let $e=(e_1,\ldots,e_r)$ be a regular unit $r$-gon, and
put $w=r\sin(\pi/r)$, $N_b=\binom{b+r-1}{r-1}$,
$B^\pm=T^\pm_{b,\ldots,b}$. Set $c_+=0$, $c_-=r$. Then
\[
 H(B^\pm;e)\ge rw(b-c_\pm-\log N_b),\qquad
 H(B^\pm;x)\ge\frac{H(B^\pm;e)}r\sum_i\langle e_i,x_i\rangle
\]
for all planar placements $x$. In particular, over every field,
\[
 2^{rb}N_b^{-r}\le\widetilde{\mathrm R}(B^+)
       \le\mathrm R(B^+)\le2^{rb}.
\]
\end{theorem}
\begin{proof}
There are $N_b$ sectors in $U_b^\pm$. The sum bound and
Lemma~\ref{lem:partition-flat} give one with price at least
$w(b-c_\pm-\log N_b)$. Its $r$ cyclic permutations have equal
price by isometry invariance, since at fixed counts a site permutation
changes the shuffle sign by a constant. Their product is a restriction
of $B^\pm$ on $r$ consecutive $b$-column blocks, prescribing the
cyclic counts block by block. Each site has total count $b$ and all
interblock sign contributions are constant. This proves the first
bound. Average a subgradient of $x\mapsto H(B^\pm;x)$ at $e$ over
the dihedral symmetries. Each reflection fixing $e_i$ forces its
component to be radial, and rotations give the same radial coefficient
at every site. Homogeneity identifies this coefficient as
$H(B^\pm;e)/r$, proving the second bound.

On these sites the price is $w$ times the logarithm of a normalized
spectral point, so the unsigned lower bound follows. For the ordinary
rank upper bound, sum over $S\subseteq[rb]$ the products of the
$r$ local sums $\sum_{A\subseteq S,\,|A|=b}x_{i,A}$, weighted by
$(-1)^{rb-|S|}$. Inclusion--exclusion selects exactly the partitions.
\end{proof}

\section{Holding tensor sites in a square}\label{sec:rectangle}
Let $R=[-3,3]^2$ and let $l_-,l_+$ and $u_-,u_+$ be its lower and
upper corners. A wire has price equal to its endpoint distance. We
work over the algebraic closure. Six sets of wires constrain a tensor
site to $R$ and can be placed at the same cost at every point of it (Figure~\ref{fig:rectangle}).

\begin{lemma}\label{lem:rectangle-hinge}
In a complete CAT$(0)$ space containing $R$ isometrically, put
\[
 h=d(l_-,a)+d(a,l_+)+d(u_-,b)+d(b,u_+)-12,
 \quad v=d(a,y)+d(y,b)-6,
 \quad P_Q=Q^4h+Qv .
\]
For each $y\in R$ there are $a,b\in R$ with $h=v=0$. For arbitrary
$a,b,y$ and integers $Q\ge1$ one has $P_Q\ge-3/Q^2$. If $P_Q\le C$
for a fixed $C\ge0$, then $d(y,R)=O_C(Q^{-1/2})$.
\end{lemma}
\begin{proof}
For $y\in R$ take $a,b$ directly below and above it on the horizontal
sides. For the converse, suppose a point's distances to the ends of a
segment of length $D$ sum to $D+e$. Divide the segment in the ratio
of these two distances. The CAT$(0)$ squared-distance inequality at
the dividing point bounds its distance from the given point by
$\tfrac12\sqrt{2De+e^2}$. Thus there are $a_0,b_0$ on the lower
and upper sides with $d(a,a_0)+d(b,b_0)\le\sqrt{6h}+h/2$. Since
$d(a_0,b_0)\ge6$,
\[
 P_Q\ge (Q^4-Q/2)h-Q\sqrt{6h}\ge-3/Q^2.
\]
The same quadratic in $\sqrt h$ gives $h=O_C(Q^{-4})$ when
$P_Q\le C$. It follows that $d(a,a_0)+d(b,b_0)=O_C(Q^{-2})$ and
$v\le C/Q$. The distance sum from $y$ to $a_0,b_0$ exceeds their
distance by $O_C(Q^{-1})$. The segment estimate on
$[a_0,b_0]\subset R$ proves the claim.
\end{proof}

\begin{figure}[H]
\centering
\setlength{\unitlength}{0.60mm}
\begin{picture}(84,76)(-12,-8)
\color{black!35}
\multiput(0,0)(0,4){15}{\line(0,1){2}}
\multiput(60,0)(0,4){15}{\line(0,1){2}}
\color{black}\linethickness{0.6pt}
\put(0,0){\line(1,0){60}}
\put(0,60){\line(1,0){60}}
\put(22,0){\line(0,1){60}}
\put(5,24){\line(1,0){17}}
\color{blue!55!black}
\put(22,24){\line(4,3){16}}
\put(38,36){\circle*{1.8}}
\put(40,36){\makebox(0,0)[l]{$e_i$}}
\put(31,27){\makebox(0,0)[l]{$q$}}
\color{black}
\put(0,0){\circle*{1.5}}\put(60,0){\circle*{1.5}}
\put(0,60){\circle*{1.5}}\put(60,60){\circle*{1.5}}
\put(22,0){\circle*{1.8}}\put(22,60){\circle*{1.8}}
\put(22,24){\circle*{2}}
\put(-2,-3){\makebox(0,0)[r]{$l_-$}}
\put(62,-3){\makebox(0,0)[l]{$l_+$}}
\put(-2,63){\makebox(0,0)[r]{$u_-$}}
\put(62,63){\makebox(0,0)[l]{$u_+$}}
\put(22,-4){\makebox(0,0){$a_i$}}
\put(22,64){\makebox(0,0){$b_i$}}
\put(20,27){\makebox(0,0)[r]{$y_i$}}
\put(3,24){\makebox(0,0)[r]{$T_i$}}
\put(11,3){\makebox(0,0){$Q^4$}}
\put(41,57){\makebox(0,0){$Q^4$}}
\put(25,12){\makebox(0,0)[l]{$Q$}}
\put(25,45){\makebox(0,0)[l]{$Q$}}
\end{picture}
\caption{Each input has four horizontal bundles of weight $Q^4$, two vertical bundles of weight $Q$, and a signal bundle of weight $q$. The auxiliary cost is $12Q^4+6Q$ throughout the square.}
\label{fig:rectangle}
\end{figure}

\begin{proposition}\label{prop:flat-port}
Let $T$ be a nonzero $r$-tensor, $e_i$ unit vectors in the plane, and
$q$ a positive integer. Suppose the flat price $H$ satisfies
\[
              H(T;x_1,\ldots,x_r)\ge q\sum_i\langle e_i,x_i\rangle
              \qquad(x_i\in R).
\]
For each $\epsilon>0$ there exist integers $Q,k\ge1$ and a local
linear encoding of $T^{\otimes k}$ with output $J$ at the $e_i$ and
the four corners, such that
\[
 H(J)\ge k(B+rq-\epsilon),\qquad B=r(12Q^4+6Q).
\]
The map on party $i$ is given by one functional at each of three sites
$y_i,a_i,b_i$. It uses $kq$ binary wires from $y_i$ to $e_i$,
$kQ$ from $y_i$ to each of $a_i,b_i$, and $kQ^4$ from $a_i$ to
each lower corner and from $b_i$ to each upper corner. Its input
is the $i$th leg at $y_i$.
\end{proposition}
\begin{proof}
Fix the price on the finite terminal set of corners and $e_i$. For a
tensor $U$ with extra sites, the price-extension theorem identifies
$\inf_{H'}H'(U)$ over extensions of this price with
$\sup_{k,\ell} H(\ell(U^{\otimes k}))/k$, where $\ell$ consists of
one functional at each extra site. For the trivial valuation, the
natural-log prices in \cite[Theorem~5.1]{mm} are $(\ln 2)H$ with the
same wire distances. Every
extension embeds in a complete CAT$(0)$ spectral space. The closed
convex hull of the base has its original flat distances and tensor
prices, by geodesic determination \cite[Theorem~4.3]{geo},
\cite[Lemma~5.2]{mm}. Thus each extension contains the same priced
square $R$.

Form $U$ by taking the tensor product of $T$ at the $y_i$ with the
wires specified at $k=1$. Its extended price less $B$ is
\[
 H'(T;y)+q\sum_i d(y_i,e_i)+\sum_iP_Q(a_i,b_i,y_i).
\]
The placement $y_i=0$ attains $rq$. Whenever the displayed expression
is at most $rq+1$, each individual penalty is bounded above independently of $Q$, since the first two
terms are nonnegative and the remaining penalties are at least
$-3/Q^2$. By Lemma~\ref{lem:rectangle-hinge}, each $y_i$ is within
$O(Q^{-1/2})$ of some $x_i\in R$. Transporting a leg of dimension $d_i$ costs at most
$d(y_i,x_i)\log_2 d_i$. The signal distances also change by
$o(1)$. The displayed price is therefore at least
$q\sum_i(\langle e_i,x_i\rangle+\lVert e_i-x_i\rVert)-o(1)
\ge rq-o(1)$. Choose $Q$ and then a power and functionals in the
supremum to obtain the asserted bound. Each functional may couple
all $k$ copies at its site. The three sites belonging to a party
meet only that party's input and its own wires, so their contractions
define the stated local map.
\end{proof}

\section{From a planar price to a circuit lower bound}\label{sec:flat-transfer}

Let $T=T^\pm_{a,\ldots,a}$ be the ordered-partition tensor with $r$
parties, $a\ge1$ elements in each part and $b=ra$ columns. Write
$P_n$ for the corresponding row permanent or determinant. Place the
parties at the ordered vertices $e_1,\ldots,e_r$ of a regular
$r$-gon on the unit circle. We use the isometry-invariant planar price
$H$ over the algebraic closure of the ground field.

\begin{theorem}[Planar price transfer]\label{thm:flat-transfer}
For every $r\ge3$ and $a\ge1$,
\[
 \liminf_{n\to\infty}\frac{\log_2(1+\bc(P_n))}{n}
       \ \ge\ \frac{H(T;e_1,\ldots,e_r)}{\pi b}.
\]
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:balanced-price},
\[
 H(T;x)\ge c\sum_i\langle e_i,x_i\rangle,
 \qquad c=H(T;e)/r.
\]
We may assume $c>0$. For an integer $k$ large enough that
$q=\lfloor kc\rfloor\ge1$, the tensor $T^{\otimes k}$ satisfies
the same inequality with coefficient $q$: use nonnegativity of
the price when the sum on the right is negative.

Apply Proposition~\ref{prop:flat-port} to $T^{\otimes k}$, the
square $[-3,3]^2$ and the integer $q$ at every party. For any
$\epsilon>0$ it gives a power $m$, fixed local functionals at the
openings, and an output tensor $J$ with
\begin{equation}\label{eq:encoded-price}
                    H(J)\ge m(B+rq-\epsilon).
\end{equation}
Here $B$ is the total nominal cost of the $r$ rectangle constructions
before taking the $m$th power. The input to $J$ is $T^{\otimes km}$.
Keep the factorization of its local maps from that proposition.
If an input is supplied at any point $p$ of the square, the other two
openings of that party can be placed vertically below and above $p$
on its horizontal sides. All rectangle wires then have exactly their
nominal cost, regardless of $p$.

Take $L=\lfloor n/(bkm)\rfloor$ disjoint groups of $km$ copies of
$T$, padding the remaining rows and columns by an identity.
Rotate group $\ell$ and its rectangle by angle $2\pi\ell/(rL)$,
for $0\le\ell<L$. Read all $N=rL$ party visits in angular order.
At each visit assign $a$ rows to each of the $km$ corresponding
column blocks. Only the $b$ columns of the designated block are
allowed at those rows, and each local subset must occur in increasing
order. A finite-state matrix evaluation stores the $km$ subsets of
that visit, emits one letter for their tuple at its last row, and
resets for the next visit. For fixed $r,a,k,m$ the storage per visit
is fixed. Row-dependent transition matrices can enforce its block
and row assignments. The input permutation uses every column once,
so its surviving words are exactly the independent ordered partitions
in all the blocks. For the determinant, rearranging the fixed-length
lists contributes only a constant shuffle sign. After that sign is
removed, the coefficient tensor of the degree-$N$ word on the visit
letters is $(T^{\otimes km})^{\otimes L}$ in the indicated order.
The alphabet for a visit may be indexed by that visit; projecting a
coefficient position to its prescribed alphabet is a local map.
Extract the degree-$n$ source component first, evaluate its matrices, take the specified entry, and then extract degree $N$. These operations have polynomial overhead in $n$ and are linear on the prescribed source coefficient space. Thus they also give the required border
simulation in fixed formats.

We apply the three-interval circuit cut to this word before applying
the local maps producing $J$. Each visit is now one coefficient
position. Its unit signal direction $u_v$ runs through the $N$ regular
directions in order. The prefix sums of the vectors $mq\,u_v$ are
the vertices of a regular polygon of circumradius
\[
                  R=\frac{mq}{2\sin(\pi/N)}.
\]
For a size-$s$ approximating circuit, the homogenized simulation has
$H_0\le\operatorname{poly}(n)(s+1)$ gates. Stop at a triangle
containing the polygon centre, as in the three-interval cut.
There are at most $(N+1)^3$ stopping triples. For each triple,
summing the contexts of all occurrences of a stopped gate gives a
tensor of rank at most $H_0$ on the three cyclic intervals.
The circle calculation supplies hub vectors $z_1,z_2,z_3$ with
norm at most two and common-label width one, such that
\[
       mq\sum_v\langle u_v,z_{\mathrm{part}(v)}\rangle=2R.
\]
It applies to these exact prefix sums regardless of the size of
their common step.

Place the three factors of a rank decomposition at $tz_1,tz_2,tz_3$,
where $0<t<1$. The gate label costs at most $t\log_2 H_0$.
Every visit lies wholly in one interval. Its input functional can
therefore consume its entire leg at that interval's hub, inside its
rotated square. Place its two auxiliary openings as above. The total
rectangle cost is $LmB$ in every summand. The signal wires together
cost at most
\[
             Lmrq-2tR+2Lmrq\,t^2
\]
by $\lVert u-tz\rVert\le1-t\langle u,z\rangle+
t^2\lVert z\rVert^2/2$ for unit $u$. All physical output sites of all
groups lie in a fixed disk. Taking the ordinary sum over the triples
therefore adds only $O(\log(N+1))$ to the largest price bound. This
upper bound passes to border limits after the same fixed local maps.
The intended output is a product of $L$ rotated copies of $J$ and
has price $L H(J)$. Comparing with \eqref{eq:encoded-price} gives
\[
      \log_2 H_0\ \ge\
          2R-Lm(\epsilon/t+2rqt)-O(\log(N+1)/t).
\]
Fix $k$ and $t$, then fix the hinge precision $\epsilon$ and
the resulting network and power $m$, before letting $n$ tend to
infinity. The normalized lower bound is
$[rq/\pi-\epsilon/t-2rqt]/(kb)$. Send $\epsilon$ to zero,
then $t$ to zero, and finally $k$ to infinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:balanced-price} gives, for either sign and fixed $r$,
\[
 H(T^\pm_{a,\ldots,a};e)
       \ge ra\,r\sin(\pi/r)\,[1-O_r(\log(a+1)/a)].
\]
Apply Theorem~\ref{thm:flat-transfer} and let $a$ tend to infinity.
The normalized logarithmic border size is at least
$r\sin(\pi/r)/\pi$. Letting $r$ tend to infinity gives one.
The column-subset expansion gives $C(P_n)=O(n2^n)$.
Appendix~\ref{sec:uniform} proves that the lower threshold is uniform in the field.
\end{proof}

\section{Sparse commutation relations}\label{sec:sparse}
In the partially commutative algebra $A_G(K)$, distinct generators
commute exactly when they are nonadjacent in $G$. Its trace basis is
the set of words modulo adjacent commuting swaps. We take border
closure in this basis. A row board is a set of allowed matrix cells;
its restriction sets all other entries to zero.

\begin{theorem}\label{thm:sparse-near-one}
There is an absolute $C$ such that, for each sufficiently large
integer $D$, a single finite board template determines graphs
$G_{D,n}$ on the $n^2$ matrix entries, of maximum degree at most $D$
and with at most $Dn$ nonisolated vertices. For every field and both
row polynomials, the full polynomial and its board restriction in
$A_{G_{D,n}}(K)$ satisfy
\[
 \liminf_{n\to\infty}\frac{\log(1+\bc(P_n))}{n}
 \ge 1-C\left(\frac{\log D}{D}\right)^{2/3}.
\]
The template depends only on $D$, and the bound is uniform in the
field. The restricted polynomials have
$O_D(n)$-size formulas after abelianization.
\end{theorem}

\begin{lemma}\label{lem:universal-row-board}
Let $b=ra$, $r\ge3$ and $0<\gamma\le1/2$. Put
$e=2\lceil\gamma a/2\rceil$ and $m=a+e$, with $a\ge2/\gamma$.
There is a bipartite board on $m$ rows, $b$ ordinary columns and $e$
private columns, with at most $O(r\log(2r)/\gamma)$ cells in each
row, such that the rows admit a perfect matching to every choice of
$a$ ordinary columns together with all $e$ private columns.
\end{lemma}
\begin{proof}
We first construct a bipartite graph on $M\ge N$ left and right
vertices in which every left set of size $t\le(1-\eta)N$ has at least
$t$ neighbors, for $0<\eta<1$. Pad the left to $u=\lceil M/N\rceil$
groups of $N$ vertices. From each group choose $d$ independent
uniform perfect matchings to the right, where
\[
 d=2+\left\lceil\frac{\ln(4\mathrm e^2u)}{-\ln(1-\eta)}\right\rceil .
\]
For fixed sets of $t$ left and $t-1$ right vertices, the probability
that all neighbors of the former lie in the latter is at most
$(t/N)^{dt}$ by sampling without replacement. There are at most
$(\mathrm e^2uN^2/t^2)^t$ such pairs, since
$\binom N{t-1}\le(\mathrm e N/t)^t$ by monotonicity of
$x\ln(\mathrm e N/x)$ on $[0,N]$. The failure probability is at most
$\sum_{t\ge1}4^{-t}<1$. Remove the padding and repeated edges. The
left and right degrees are at most $d$ and $ud$, respectively.

Take the union of two such graphs. The first goes from the $m$ rows
to the $e$ private columns with $\eta=1/2$, at a cost of
$O(\log(2/\gamma))$ cells per row. The second goes from all $b+e$
columns to the $m$ rows with $\eta=e/(2m)$, at a cost of
$O(r\log(2r)/\gamma)$ cells per row. Fix $a$ chosen ordinary columns.
Any collection of at most $e/2$ rows has at least as many private
neighbors. If $y>e/2$ rows had fewer than $y$ neighbors among the
$m$ chosen and private columns, at least $m-y+1$ of those columns
would have all neighbors in the complementary $m-y$ rows. Since
$m-y+1\le m-e/2$, the second expansion property rules this out.
Hall's theorem gives the matching.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse-near-one}]
Choose $r$ of order $(D/\log D)^{1/3}$ with a sufficiently small
absolute multiplier and put $\gamma=r^{-2}$. Next fix one
$a=a(D)\ge2/\gamma$ large enough that
\[
         r+\log\binom{a+r-1}{r-1}\le \gamma a .
\]
Use the integers $b,e,m$ of Lemma~\ref{lem:universal-row-board}.
A base block has $B=rm$ columns, consisting of $b$ ordinary columns
and $e$ private columns for each party. Give party $i$ a copy of the
lemma's $m$ rows, connected to the ordinary columns and its own
private columns. All these choices are made before choosing a field
or a sign.

For matrix order $n$ put $J=\lfloor n/B\rfloor$. Use $J$ disjoint
column blocks. In party order, visit these blocks in increasing order
with $m$ rows per visit. Pad the final $n-JB$ rows with their diagonal
cells. This is the row board. Join every allowed cell of row $v$ to
every allowed cell of row $v+1$, with no further edges. If $s$ is the
maximum number of allowed cells in one row (including padding), then
the maximum graph degree is at most $2s\le D$ by our choice of $r$.
There are at most $sn\le Dn$ nonisolated generators.

Inside any base block a supported permutation must use all $e$
private columns of each party there, hence exactly $a$ ordinary
columns at that party. For every $a$-subset choose the
lexicographically first perfect matching supplied by the lemma.
The transducer stores its $m$ observed column indices and accepts
only this representative. Thus every ordered partition of the
ordinary columns occurs once. For the determinant, order the ordinary
columns first and multiply the local transition by the sign of sorting
the observed columns. The private columns of this party pass a fixed
number of ordinary columns at later parties. Private sets are fixed,
and the base-block visit sequence fixes all inversions between blocks.
The remaining sign is the ordered partition sign up to one fixed
factor. The permanent uses unit coefficients.

Write $T=T^\pm_{a,\ldots,a}$. For the finite power $h$ required by
the encoder in the proof of Theorem~\ref{thm:flat-transfer}, group
$h$ consecutive base blocks. At a party visit to a group, store its
$h$ ordinary subsets and emit a single letter at the end. The number
of local states depends only on $B$ and $h$, for example it is bounded
by $(B+1)^{mh+1}$ for storing a padded list. The row clock uses
polynomially many states in $n$. Freeze the last $J\bmod h$ blocks
to one fixed supported permutation per block across all parties;
accept the padding diagonals and emit no letters for either. Their
sign is fixed. The $\lfloor J/h\rfloor$ groups now have exactly the
macro-word tensor $(T^{\otimes h})^{\otimes\lfloor J/h\rfloor}$ in
the required angular visit order. Changing $h$ changes only the
transition matrices and the frozen suffix within each party.

If $M_{vj}$ is the transition matrix at an allowed cell, map its
variable to $E_{v,v+1}\otimes M_{vj}$ and the forbidden ones to zero.
Every required commuting pair has zero product in both orders. The
$(1,n+1)$ block recovers the ordered evaluation. Extracting the
source degree, evaluating fixed matrices, taking this block, and
extracting the desired output degree preserve border closure with
polynomial circuit overhead, as in Theorem~\ref{thm:flat-transfer}.
The same argument applies after restricting to the board.

Each base block consumes $rm$ rows. The transfer proof therefore
gives normalized logarithmic border size at least
$H(T;e_1,\ldots,e_r)/(\pi rm)$; the rows outside the complete groups
number less than $hB+B$ for fixed $h$. By Theorem~\ref{thm:balanced-price}
this ratio is at least
\[
 \frac{r\sin(\pi/r)}{\pi}\,\frac{a}{a+e}\,(1-\gamma)
       \ge 1-O(r^{-2}+\gamma).
\]
Here $e\le 2\gamma a$. This proves the bound. The template stays fixed
in the ultraproduct argument of Appendix~\ref{sec:uniform}, which gives
a threshold uniform in the field. Finally a commutative
row permutation makes the restricted matrix block diagonal, with
$B\times B$ blocks and singleton padding. Its permanent or determinant
is their product up to a fixed determinant sign. The fixed block size
gives an $O_D(n)$ formula.
\end{proof}

\appendix

\section{Uniformity in the field}\label{sec:uniform}
One can take the remainder $o(n)$ uniformly over fields. Otherwise
choose algebraically closed fields $K_j$ and orders $n_j\to\infty$
violating the bound at some fixed coefficient $c<1$. Pass to a subsequence on which the same sign violates it. Select the
isometry-invariant homogeneous Euclidean prices $H_j$ over these
fields. Fix a nonprincipal ultrafilter and let $K=\prod_{\mathcal U}
K_j$. This is an algebraically closed field. For a nonzero tensor
$T=[T_j]$ of fixed finite format over $K$ and a fixed real tuple $x$
of plane sites, set
\[
             H(T;x)=\lim_{\mathcal U} H_j(T_j;x).
\]
The tensor $T_j$ is nonzero almost everywhere. Transport to one
site gives a common finite bound. A different choice of coordinate
representatives agrees almost everywhere. On every finite site set
of positive width $D$ the function $2^{H/D}$ is a spectral point:
the restriction, direct-sum, product, zero and unit laws follow
coordinatewise, since each linear map over $K$ likewise has
coordinate representatives. The configurations have the same
wire distances and shared-bit width on every field. Compatibility,
Euclidean invariance, homogeneity and convexity also pass to this
limit. Thus $H$ is an admissible flat price for the argument above.

Choose the fixed parameters $r,b,k,t,Q,m$ and the finitely many
coordinates of a closing network over $K$ with strict margin over
$c$. Representatives of these coordinates specify networks of the
same dimensions over $K_j$. The output is a polynomial in those
coordinates with integer coefficients, so its $H_j$-price tends to
its $H$-price along the ultrafilter. The same strict margin therefore
holds almost everywhere after a small fixed weakening. All
remaining bounds on the row simulation, degree homogenization,
number of circle cuts and output-site widths are uniform once these
finite formats are fixed. Hence the circle inequality at $n_j$ gives
a coefficient strictly above $c$ almost everywhere, a contradiction.

\section{Determinant circuits from central coordinates}
\label{sec:sparse-det-upper}
A central change of coordinates converts a linear budget of noncentral
entries into disjoint column constraints.

\begin{theorem}\label{thm:sparse-det-upper}
Let $D\ge0$ be an integer. If at most $Dn$ entries of an $n\times n$
matrix of generators are noncentral, its row determinant has an exact
circuit of size
\[
       n^{O(1)}(2^{D+1}-1)^{n/(D+1)}
\]
over every field. The same bound holds for the row permanent in
characteristic two.
\end{theorem}
\begin{proof}
Write $X_i$ for the $i$th row, and let $A$ be the algebra generated
by the entries. The subring $Z$ generated by $K$ and the central
entries lies in the center of $A$. Put $q=D+1$ and
$s=\lfloor n/q\rfloor$. There are at most $\lfloor Dn/q\rfloor$ rows
containing at least $q$ noncentral entries, so at least
$n-\lfloor Dn/q\rfloor\ge s$ rows contain at most $q-1$ such entries.
Select $s$ of them and assign to each a disjoint set
$I_i\subseteq[n]$ of $q$ coordinate positions.

For each selected row write $X_i=\sum_{u\in I_i}x_{iu}v_{iu}$,
with $x_{iu}\in A$ and $v_{iu}\in Z^n$. Use one coefficient $1$ for
the row consisting of its central entries and zero elsewhere.
For each noncentral entry use that entry as coefficient and its
standard coordinate vector as $v_{iu}$. Pad with zero terms.
With a central indeterminate $t$, replace $v_{iu}$ by
\[
              v_{iu}(t)=(1-t)e_u+t v_{iu}.
\]
This gives the deformed matrix $X(t)$; the other rows are unchanged.
Let row $u$ of a central matrix $B(t)$ be $v_{iu}(t)$ when
$u\in I_i$, and $e_u$ at each unassigned coordinate. Thus $B(0)=I$.
The entries of $X(t)$ are affine in $t$, so
$\Det(X(t))$ is a polynomial in $t$ of degree at most $n$ and
$\Det(X(1))=\Det(X)$.

Compute over $A[t]/(t^{n+1})$. The matrix $B$ over the central
subring $Z[t]/(t^{n+1})$ is invertible, with the explicit formula
\[
               B^{-1}=\sum_{j=0}^{n}(I-B)^j .
\]
To compute $\det B$, ordinary Gaussian elimination in this central
ring needs only pivots $u$ with constant term one, since $B(0)=I$.
Replace each reciprocal by $\sum_{j=0}^{n}(1-u)^j$ and multiply the
pivots. Put $Y=X(t)B^{-1}$. The selected row $Y_i=\sum_{u\in I_i}x_{iu}e_u$
is supported in $I_i$. For every matrix $U$ over an associative
algebra and every central matrix $C$, expansion in the given row
order gives $\Det(UC)=\Det(U)\det(C)$. Indeed, the central coefficient
of $U_{1j_1}\cdots U_{nj_n}$ in the expansion is the determinant of
$C$ with ordered rows $j_1,\ldots,j_n$. It vanishes for a repetition,
and otherwise is the permutation sign times $\det(C)$. Applying
the identity to $X(t)=YB$ gives
\[
                        \Det(X(t))=\Det(Y)\det(B).
\]

Use the ordinary column-subset recurrence for $\Det(Y)$, appending
the next entry on the right with its inversion sign. At each layer
retain only subsets $S$ for which $S\cap I_i\ne\varnothing$ for
every selected row already processed and $I_i\setminus S\ne\varnothing$
for each selected row still to come. Every nonzero permutation term
meets these requirements at every layer, since row $i$ must use a
column of $I_i$. Hence this pruning preserves the answer. In each
disjoint $q$-set at least one of its $2^q$ membership patterns is
forbidden, regardless of the layer. Each layer therefore has at most
\[
       (2^q-1)^s2^{n-qs}=2^n(1-2^{-q})^s
               \le (1-2^{-q})^{-1}(2^q-1)^{n/q}
\]
states. There are $n+1$ layers and only polynomially many operations
per state.

Finally, arithmetic modulo $t^{n+1}$ is simulated by coefficient
arrays of length $n+1$, using addition and truncated convolution.
Multiplication by $\det B$ recovers the coefficients of the original
$\Det(X(t))$ through degree $n$, which are all its coefficients.
Adding them evaluates this polynomial at $t=1$ exactly over any
field. All matrix and coefficient-array operations have polynomial
overhead and require no division.
\end{proof}

For unequal row budgets, let $d_i$ be the number of noncentral entries
in row $i$. For any set $I$ with $\sum_{i\in I}(d_i+1)\le n$, assigning
$d_i+1$ positions to row $i$ gives
\[
 C(\Det(X))\le n^{O(1)}2^n\prod_{i\in I}(1-2^{-d_i-1}).
\]
In particular, at most $k\le n$ noncentral entries give an
$n^{O(1)}2^k$-size circuit by selecting the fully central rows.

\begin{corollary}\label{cor:noncentral-threshold}
Let $A(n)$ be integer budgets with $0\le A(n)\le n^2$. There is a
single graph family on the matrix entries, with at most $A(n)$
noncentral generators, for which both row polynomials have exact
and border size $2^{n+o(n)}$ uniformly over all fields, if and only if
\[
                         A(n)/n\longrightarrow\infty.
\]
In this case its maximum degree may also be bounded by any prescribed
positive integer sequence $D(n)\to\infty$.
\end{corollary}
\begin{proof}
If $A(n)/n$ does not tend to infinity, some infinite subsequence
has $A(n)\le Dn$ for a fixed integer $D$. Theorem~\ref{thm:sparse-det-upper}
gives a determinant exponent strictly below one on that subsequence.
For the converse, choose fixed degrees $D_j$ in
Theorem~\ref{thm:sparse-near-one} whose limiting lower exponents exceed
$1-1/(2j)$. Choose strictly increasing thresholds $N_j$ so that, for every
$n\ge N_j$, both lower bounds exceed $2^{(1-1/j)n}$ over every field,
$D_jn\le A(n)$, and $D_j\le D(n)$. At order $n$ use the template for
the largest $j$ with $N_j\le n$, and the edgeless graph below $N_1$.
This index tends to infinity.
The usual $O(n2^n)$ exact upper bound completes the claim.
\end{proof}

\section{Degree-three graphs and paths}\label{sec:smallgraphs}
An $a\times a$ matrix evaluation replaces each arithmetic gate by $O(a^3)$ scalar gates. Degree extraction before substitution and taking a matrix entry afterwards preserve border closure. The following constructions use matrices over the free algebra on $z_0,z_1$.

\begin{theorem}\label{thm:sparse}
For every \(n\) there is a graph of maximum degree three on the \(n^2\) matrix entries, with \(O(n)\) nonisolated vertices, such that over every field
\[
 \min\{\log(1+\bc(\Perm_n)),\log(1+\bc(\Det_n))\}
       \ge \frac{n}{2\pi}-O(\sqrt{n\log(n+1)}).
\]
The same estimates hold for multilinear restrictions of the two polynomials whose abelianizations have linear-size formulas.
\end{theorem}
\begin{proof}
Use the edgeless graph for \(n=1\). For \(n\ge2\) set \(k=\lfloor(n+2)/4\rfloor\). In order, visit the labels \(1,\ldots,k,1,\ldots,k\). Group consecutive visits into pairs, and place two singleton rows between successive pairs. The core has \(n_0=4k-2\) rows. Let \(\sigma\) exchange the two rows visiting each label. A visit row \(i\) has two active entries, its diagonal for bit zero and column \(\sigma(i)\) for bit one. A singleton has only its diagonal. Join every active entry of one row to every active entry of the next, with no other edges. The successive row sizes repeat \(2,2,1,1\), so the two rows neighboring any row have total size at most three.

Every permutation supported on this board chooses a disjoint transposition or two diagonals for each label. In visit row \(i\) substitute \(E_{i,i+1}z_b\) at bit \(b\). At a singleton use \(E_{i,i+1}\). Put identities on the padding diagonals and zero elsewhere. In the determinant negate the bit-one entry at the first visit to each label. This cancels exactly the sign of the chosen transpositions. Among core rows, images in the same row or in rows at distance at least two have zero products in both orders. The padding identities commute with every image. The \((1,n_0+1)\) entry is \(D_k\) for both signs. Corollary~\ref{cor:word} proves the estimate. On the active board the abelianization is the product of the inserted diagonals and \(x_{ii}x_{jj}\pm x_{ij}x_{ji}\) over the pairs of visits.
\end{proof}

\begin{theorem}\label{thm:path}
For every even \(m\) the path on \(m\) generators supports a homogeneous polynomial \(F_m\) of individual degree two with
\[
 \log(1+\bc(F_m))\ge m/\pi-O(\sqrt{m\log(m+1)}).
\]
Both its abelianization and its commutative coefficient table have linear-size formulas.
\end{theorem}
\begin{proof}
Let \(m=2k\), give consecutive \(z_1,\ldots,z_m\) the edges of the path, and take
\[
 F_m=\sum_{b\in\{0,1\}^k}
       \left(\prod_{j=1}^k z_j^{1+b_j}\right)
       \left(\prod_{j=1}^k z_{k+j}^{2-b_j}\right),
\]
with products in increasing order. Each word has degree \(3k\). Mark an exponent of two at position \(j\) by \(Y_j\). The coefficient table is \(\prod_{j=1}^k(Y_j+Y_{k+j})\). Its abelianization is \((\prod_{h=1}^m z_h)\prod_{j=1}^k(z_j+z_{k+j})\).

Use distinct auxiliary addresses \(u_h\) outside \([m+1]\), and substitute
\[
 Z_h=E_{h,h+1}M_{h,0}+E_{h,u_h}M_{h,1}+E_{u_h,h+1}.
\]
The direct step of \(Z_h\) emits \(M_{h,0}\) and its square emits \(M_{h,1}\). A single step ending at \(u_h\) cannot reach the final address. Nonconsecutive matrices have disjoint address supports. Take \((M_{h,0},M_{h,1})=(z_0,z_1)\) for \(h\le k\), and \((z_1,z_0)\) afterwards. The \((1,m+1)\) entry is \(D_k\). Apply Corollary~\ref{cor:word}.
\end{proof}

The same construction gives a path family indexed by permutations. Take two visit rows for each of \(k\) bits in repeated-word order and keep their two diagonal and two exchange entries. Give the resulting \(4k\) cells path generators in row-major order. For each supported permutation write the ordered monomial with exponent two on its chosen cells and one elsewhere. In the preceding evaluation use \(M_{h,0}=1\) at every cell, and \(M_{h,1}=z_0\) on diagonals or \(z_1\) on exchanges. The sum extracts \(D_k\) and hence has log border size at least \(2k/\pi-O(\sqrt{k\log(k+1)})\). Its coefficient table is the product of one quadratic binomial per bit. If instead all cells of an \(N\times N\) matrix form the path and all permutations are used, set \(M_{h,1}=x_{ij}\) at cell \((i,j)\). The extracted entry is \(\Perm_N\), so Theorem~\ref{thm:main} gives the corresponding bound in matrix order, up to a polynomial simulation factor.

\section{Bilinear sums of squares}\label{sec:sos}
Sra treats the corresponding problem for any fixed number of factors \cite{sra}. Here let \(R(q)\) be the fewest complex bilinear forms whose squares sum to \((\sum_{i=1}^q a_i^2)(\sum_{j=1}^q b_j^2)\).
\begin{theorem}
One has \(R(q)=q^{\sqrt2+o(1)}\).
\end{theorem}
\begin{proof}
Polarizing a representation with \(R\) forms in both arguments gives
\[
 2\langle a,c\rangle\langle b,d\rangle
 =\sum_{j=1}^R\bigl(B_j(a,b)B_j(c,d)+B_j(a,d)B_j(c,b)\bigr).
\]
For \(q=2^r\), place the four vector indices at \(e_1,e_2,-e_1,-e_2\) in that order. The left side has price \(4r\). Each of the two sums on the right has rank at most \(R\) across its cut of the square into two adjacent pairs. For that cut let \(v\) be the normalized sum of the unit vectors in the first pair and place the two factors at \(tv,-tv\). The four terminal legs cost at most \(4r-2\sqrt2\,rt+2rt^2\) in total. The label costs \(2t\log R\), and summing the two tensors costs at most \(2\sqrt2\). Thus \(\log R\ge\sqrt2\,r-O(\sqrt r)\) on taking \(t=r^{-1/2}\). Restriction to the preceding power of two gives \(R(q)\ge q^{\sqrt2-o(1)}\) for all \(q\). Khoruzhii's construction \cite[Corollary 3]{khor} supplies the upper bound.
\end{proof}

\section{Disjoint noncommuting pairs}\label{sec:pairs}
Write \(L_a(u)=au\) and \(R_b(u)=ub\) for left and right multiplication in an algebra. Suppose we assign commuting linear operators to ordinary variables. An arithmetic formula in these variables can be evaluated on an argument \(u\) by passing that argument to both branches of a sum. At a product apply the right subtree first, then the left. Each node is visited once. The resulting arithmetic circuit may reuse its argument at any sum.

\begin{proposition}\label{prop:normal}
Partition the noncentral generators into two internally commuting sets \(L,R\). Suppose every word in \(F\) can be ordered, using the defining commutations, with all letters of \(L\) before those of \(R\). An ordinary formula of size \(s\) for \(F^{\ab}\) gives a circuit of size \(O(s+1)\) for \(F\) in \(A_G\).
\end{proposition}
\begin{proof}
Assign \(L_a\) to \(a\in L\), \(R_b\) to \(b\in R\) and multiplication to central letters. The operators commute since left and right multiplication commute and each class is internally commuting. Applied to the unit, every monomial has its prescribed trace. Evaluating the formula on the unit proves the bound.
\end{proof}

\begin{corollary}\label{cor:matching}
For any sequence of matchings, the row permanent has quasipolynomial-size circuits exactly when the ordinary permanent does. The equivalence holds for border size as well. The row determinant has quasipolynomial-size circuits over every field, and so does the row permanent in characteristic two.
\end{corollary}
\begin{proof}
In each pair put the earlier-row endpoint in \(L\) and the later one in \(R\), breaking ties arbitrarily. Two entries from the same row never occur together. Every swap needed to move the \(L\) letters first therefore exchanges commuting letters. A size-\(s\) ordinary circuit of polynomial degree \(d\) gives a formula of size \((s+d+1)^{O(\log(d+1))}\) by arithmetic depth reduction \cite{vsbr}. Apply Proposition~\ref{prop:normal}. For border size, extract the degree-\(n\) component of each approximant first. Placing \(L\) before \(R\) defines a linear map on all ordinary degree-\(n\) coefficients, so the lift preserves closure. Abelianization gives the converse. The ordinary determinant has polynomial-size circuits \cite{burg} and equals the permanent in characteristic two.
\end{proof}

We give two further simulations for a matching \(\{x_i,y_i\}_{i=1}^q\). They allow the order within a pair to vary across the support. Coefficients may also involve central variables.

\begin{theorem}\label{thm:lifts}
Suppose each word in \(F\) uses each noncentral letter at most once. For pair \(i\) let \(\mathcal W_i=\{1,x_i,y_i,x_i y_i,y_i x_i\}\), and write
\[
 F=\sum_{\mathbf w} c_{\mathbf w}\prod_i w_i,\qquad
 G=\sum_{\mathbf w} c_{\mathbf w}\prod_i Y_{i,w_i}.
\]
An ordinary formula of size \(s\) for \(G\) gives a matching-algebra circuit of size \(O((s+1)^2)\) for \(F\).

If each pair has just two prescribed local words \(w_{i,0},w_{i,1}\) of arbitrary lengths, a size-\(s\) ordinary \emph{circuit} for the binary table \(\sum_b c_b\prod_i Z_i^{b_i}\) gives a circuit for \(\sum_b c_b\prod_i w_{i,b_i}\) of size polynomial in \(s+q+D\), where \(D=\sum_i\max_j |w_{i,j}|\).
\end{theorem}
\begin{proof}
For the first assertion take a central parameter \(t\) and set
\[
 A_i=L_{x_i+t y_i},\qquad B_i=R_{x_i},\qquad C_i=(A_i-B_i)/t .
\]
These operators commute over \(K(t)\), and central variables act by multiplication. For the five local words in the order displayed, substitute \(\Id,B_i,C_i,A_iC_i,B_iC_i\). On the unit these give
\(1,x_i,y_i,x_iy_i+t y_i^2,y_ix_i\), respectively. Every table monomial uses one choice per pair and distinct pairs commute. Its constant coefficient in \(t\), after evaluation on the unit, is the desired trace. Compile the formula by the recursion above. Each leaf shifts the Laurent degree of its argument by \(O(1)\), and at a product the two shift bounds add. All intermediate exponents therefore lie in an interval \([-O(s+1),O(s+1)]\). Storing its coefficients at each of the \(O(s+1)\) steps implements the computation over \(K\).

For the second assertion replace the noncentral letters \(x\) by \(1+tx\) modulo \(t^{D+1}\), obtaining word polynomials \(W_{i,j}\). Each \(W_{i,0}\) has constant term one. The elements \(T_i=W_{i,0}^{-1}W_{i,1}\) commute across distinct pairs, so the ordinary circuit may be evaluated at the \(T_i\). Multiplying on the left by \(\prod_i W_{i,0}\) gives \(F(1+tX)\). Truncated convolution and the recursion for an inverse with constant term one use polynomially many gates. This output has degree at most \(D\) in \(t\), so its coefficients are complete. Substitute \(x-1\) for every noncentral \(x\) and sum the coefficients to recover \(F\).
\end{proof}

The same operator argument quantifies the effect of the standard embedding of a trace algebra in a matching algebra \cite[Lemma~3.1]{acdm}. For each edge \(e=\{i,j\}\), give \(x_i,x_j\) private copies \(x_i^e,x_j^e\) forming one noncommuting pair. Map \(x_i\) to the product \(\Delta(x_i)\) of its incident copies and keep isolated letters as central variables. The projections onto edge pairs, together with the isolated-letter counts, determine a trace. Indeed a first letter of one representative can be moved to the front of any other with the same projections, and induction removes the remaining letters. This proves injectivity.

Suppose the edges admit an orientation such that, on each edge, all occurrences of its tail precede all occurrences of its head in every trace of \(F\). Write \(\Delta(x_i)=a_i b_i\), with outgoing copies in \(a_i\) and incoming copies in \(b_i\). At an isolated vertex take \(a_i=x_i,\ b_i=1\). The operators \(L_{a_i}R_{b_i}\) commute and give \(\Delta(F)\) when the ordinary polynomial \(F^{\ab}\) is evaluated on the unit. Hence a formula of size \(s\) for \(F^{\ab}\) gives a circuit of size \(O(s+|V|+|E|)\) for \(\Delta(F)\). Conversely, sending one copy of each generator to that generator in the ordinary polynomial ring and its other copies to one recovers \(F^{\ab}\). For the multilinear board restriction following Theorem~\ref{thm:sparse}, orient the edges by row order. The image has linear-size circuits, while the original restriction has exponential border size.

\par\medskip\noindent\textbf{Acknowledgment.}\enspace
The author used OpenAI's GPT-6.2 Astra to formulate results, develop and review proofs, and prepare the manuscript.

\end{document}